\PassOptionsToPackage{unicode}{hyperref}
\PassOptionsToPackage{hyphens}{url}
\PassOptionsToPackage{dvipsnames,svgnames,x11names}{xcolor}
\documentclass[
  11pt,
]{article}
\usepackage{amsmath,amssymb}
\usepackage{lmodern}
\usepackage{iftex}
\ifPDFTeX
  \usepackage[utf8]{inputenc}
  \usepackage{textcomp} 
\else 
  \usepackage{unicode-math} 
  \defaultfontfeatures{Scale=MatchLowercase}
  \defaultfontfeatures[\rmfamily]{Ligatures=TeX,Scale=1}
\fi
\ifPDFTeX\else
\fi
\IfFileExists{upquote.sty}{\usepackage{upquote}}{}
\IfFileExists{microtype.sty}{
  \usepackage[expansion=false]{microtype}
  \UseMicrotypeSet[protrusion]{basicmath} 
}{}
\makeatletter
\@ifundefined{KOMAClassName}{
  \IfFileExists{parskip.sty}{%
    \usepackage{parskip}
  }{
    \setlength{\parindent}{0pt}
    \setlength{\parskip}{6pt plus 2pt minus 1pt}}
}{
  \KOMAoptions{parskip=half}}
\makeatother
\usepackage{xcolor}
\usepackage[margin=28mm]{geometry}
\providecommand{\tightlist}{%
  \setlength{\itemsep}{0pt}\setlength{\parskip}{0pt}}
\ifLuaTeX
  \usepackage{selnolig}  
\fi
\usepackage{bookmark}
\IfFileExists{xurl.sty}{\usepackage{xurl}}{} 
\hypersetup{
  colorlinks=true,
  linkcolor={Maroon},
  filecolor={Maroon},
  citecolor={Blue},
  urlcolor={Blue},
  pdfcreator={LaTeX via pandoc}}

\title{Prescribing \(p\)-adic limits of class numbers in geometric towers}
\author{requirebuzz}
\date{1 January 2027}

\begin{document}
\maketitle

\textbf{Abstract.} Over every finite field we determine all simultaneous
\(p\)-adic limits of ordinary class numbers of a geometric
\(\mathbf Z_p\)-tower of the projective line with a single totally
ramified rational point, after every finite extension of constants. On
degrees prime to \(p\) the limits range over exactly the principal units
tending to one. The proof lifts an arbitrary polynomial supported in
sufficiently high degrees through a change of one Witt coordinate. We
also characterize families admitting common ramification, prove a
quantitative equidistribution theorem for successive digits, and extend
the single-digit prescription to every countably based pro-\(p\) group
along chains of index \(p\).

\subsection{1. A simultaneous inverse
theorem}\label{a-simultaneous-inverse-theorem}

Fix any finite field \(k=\mathbf F_q\), \(q=p^f\). Consider geometric
\(\mathbf Z_p\)-extensions of \(k(X)\) unramified away from infinity and
totally ramified there. Write \(C_n\) for the smooth projective curve of
the degree \(p^n\) layer, \(C_0=\mathbf P^1\). Put \[
 h_n(d)=\#\operatorname{Pic}^0(C_n)(\mathbf F_{q^d}),
 \qquad H_d=\lim_{n\to\infty}h_n(d).
\] All limits here are \(p\)-adic. No growth condition on the
ramification is imposed. All \(h_n(d)\) are units congruent to one
modulo \(p\).

\textbf{Theorem A (exact image).} A family \((H_d)_{d\ge1}\) occurs for
a single such tower if and only if the following conditions hold.

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  For \(p\nmid D\) we have \(H_D\in 1+p\mathbf Z_p\), and \(H_D\to1\) as
  the positive integers \(D\) prime to \(p\) tend to infinity.
\item
  For \(p\nmid D\) and \(a\ge0\), \[
   H_{p^aD}=(1-q^{p^aD})\left(\frac{H_D}{1-q^D}\right)^{p^a}.
   \tag{1}
  \]
\end{enumerate}

Given any fixed initial tower through layer \(N\) in this class,
including \(N=0\), the only extra conditions are \[
 H_D\equiv h_N(D)\pmod {p^{N+1}}\qquad(p\nmid D).
 \tag{2}
\]

In particular every \(u\in1+p\mathbf Z_p\) is the limit of the ordinary
class numbers. One may simultaneously set \(H_D=1\) at every other
prime-to-\(p\) degree. Taking \(u=1\) gives limit one in a geometric
tower of unbounded genus. Taking \(u\) transcendental over \(\mathbf Q\)
gives a transcendental limit.

\textbf{Theorem B (successive digits).} For any fixed tower through
level \(n-1\), the possible functions on \(p\nmid D\) given by \[
 D\longmapsto \frac{h_n(D)/h_{n-1}(D)-1}{p^n}\bmod p
 \tag{3}
\] are exactly the finitely supported \(\mathbf F_p\)-valued functions.
These choices can be made independently at all subsequent levels. Thus
the universal congruence is sharp after every initial segment.

\textbf{Theorem C (common ramification).} Equip the prime-to-\(p\)
profiles in A with the supremum \(p\)-adic metric. One can realize every
member of a given compact set of admissible profiles with one common
sequence of upper breaks, hence with the same genera. For each profile
there are continuum many distinct extensions of the specified base with
these breaks. This works relative to a fixed initial segment as in (2).
Conversely, for any fixed sequence of breaks, the image of all towers
with these breaks is compact. Thus relative compactness is the exact
condition on a family for simultaneous realization with common breaks.
The construction chooses the breaks, with no assertion about small or
preassigned bounds.

For instance, one sequence of breaks works for all \(u\) in the example
following (2). No fixed sequence works for the whole space in A.

\subsection{2. Comparing adjacent
layers}\label{comparing-adjacent-layers}

Let \(P_n\) be the zeta numerator and \(Q_n\) the zeta function with the
unique point above infinity removed. Put \[
 Q_n(t)=\frac{P_n(t)}{1-qt},\qquad
 B_n(t)=\frac{Q_n(t)}{Q_{n-1}(t^p)}\quad(n\ge1).
\] For any finite closed point \(x\) of degree \(e\), let \(s_n\) be the
order of its Frobenius in the cyclic quotient of order \(p^n\). Its
local factor in \(Q_n\) is \((1-t^{e s_n})^{-p^n/s_n}\). If \(s_n>1\),
then \(s_n=p s_{n-1}\) and the factors cancel in \(B_n\). Consequently,
as formal series, \[
 B_n(t)=\prod_{x\ {\rm split\ at}\ n}
 \Omega(t^{\deg x})^{p^{n-1}},
 \qquad \Omega(u)=\frac{1-u^p}{(1-u)^p}.                 \tag{4}
\] Here ``split'' means completely split. The binomial theorem gives
\(B_n\equiv1\bmod p^n\). Inducting from \(Q_0=(1-qt)^{-1}\) gives
\(P_n\equiv1\bmod p\). All \(Q_n,B_n\) and their inverses belong to
\(\mathbf Z_p\langle t\rangle\), whose coefficients tend to zero. In
particular \[
 c_n=(B_n-1)/p^n\bmod p\in t\mathbf F_p[t].               \tag{5}
\] The substitution \(t^p\) is essential. At units we use restricted
series, never direct substitution in the infinite Euler product.

Let \(N_d(U)=\prod_{\xi^d=1}U(\xi)\). By the zeta formula for constant
extensions, \(N_d(P_n)=h_n(d)\) and \(N_d(Q_n)=h_n(d)/(1-q^d)\). For
\(p\nmid D\), \[
 \frac{h_n(D)}{h_{n-1}(D)}=N_D(B_n),\qquad
 \frac{N_D(B_n)-1}{p^n}\equiv D\sum_{D\mid m}[t^m]c_n\pmod p .
 \tag{6}
\] This is a finite sum over positive multiples by (5) and character
orthogonality. Thus \(h_n(D)\) converges uniformly in \(D\). For fixed
\(n\), \(h_n(D)\to1\) as \(D\to\infty\) since every reciprocal root of
\(P_n\) has positive valuation by \(P_n\equiv1\bmod p\). This proves the
necessity of decay and (2). The identity \[
 N_{pd}(Q_n)=N_{pd}(B_n)\,N_d(Q_{n-1})^p
\] gives convergence and (1) by induction on \(v_p(d)\).

\subsection{3. A polynomial lifting
assertion}\label{a-polynomial-lifting-assertion}

Use polynomial Artin--Schreier--Witt coordinates \[
 (\operatorname{Fr}-1)y=(f_0,\ldots,f_{n-1}),\qquad f_j\in k[X].
\] Here \(\operatorname{Fr}\) is the Witt \(p\)-Frobenius. Such
presentations on the affine line follow from the Artin--Schreier--Witt
sequence, since the first cohomology of the additive Witt sheaf vanishes
there by successive reduction to the additive group. Extend by
normalization. A first coordinate with nonconstant reduced part gives a
degree-\(p\) cover totally ramified at infinity. Every higher cyclic
lift is then of full degree with full inertia, since a subgroup of a
cyclic \(p\)-group surjecting on its order-\(p\) quotient is the whole
group. This implies geometric connectedness.

Choose any baseline lift. Vary the last coordinate only, by adding
\(H\in k[X]\). Write \(c_n(H)\) for (5) with this convention.

\textbf{Proposition 3.1.} There is \(R\) depending on the baseline such
that, for every \(F\in t^R\mathbf F_p[t]\), one can achieve \[
 c_n(H)-c_n(0)=F.                                         \tag{7}
\] One may preserve the last coordinate at any finite set of finite
closed points by increasing \(R\). For \(n=1\) start with \(f_0=X\) and
preserve all rational values. Their absolute traces are nonconstant,
forcing geometricity. For other first-coordinate baselines one may
preserve two same-degree points with different Frobenius values,
available by the counting argument below.

For \(z\in k_m=\mathbf F_{q^m}\) let
\(A_m(z)\in W_n(\mathbf F_p)=\mathbf Z/p^n\) be the Witt trace of the
baseline vector to \(\mathbf F_p\). Arithmetic Frobenius gives this
value by telescoping the equation. For \(z\in k_e\) and \(e\mid m\) we
have \(A_m(z)=(m/e)A_e(z)\). The last-coordinate change adds
\(p^{n-1}\operatorname{Tr}_m H(z)\) with \(\operatorname{Tr}_m\) the
absolute finite-field trace, by addition in the last Witt coordinate and
commutation of Frobenius with Verschiebung in characteristic \(p\).

We will use two facts.

\begin{itemize}
\tightlist
\item
  For a fixed prefix of length \(j\), every Frobenius class modulo
  \(p^j\) occurs at points of exact degree \(r\) for all sufficiently
  large \(r\). Indeed, over \(k_r\) twist the smooth cover of degree
  \(p^j\) by the prescribed deck transformation or its inverse according
  to convention. Its rational points over the affine line count \(p^j\)
  times the number of base elements with that Frobenius. By the Weil
  bound this gives \(q^r/p^j+O(q^{r/2}+1)\) elements. Proper subfields
  account for \(O(rq^{r/2})\). For \(j=0\) the condition is empty.
\item
  Write \(w(u)\) for the base-\(p\) digit sum and use the maximum of
  \(w(u)\) over monomials \(X^u\) as polynomial weight. On \(k_m\),
  exponents may be folded modulo \(p^{fm}-1\), retaining positive
  multiples as \(p^{fm}-1\) and constants as constants. Folding and
  carrying cannot increase weight. Products have subadditive weight and
  \(p\)-powers preserve the bound. All digit functions of \(A_m\) and
  fixed functions of those digits have polynomial representatives over
  \(k\) of bounded weight independently of \(m\). Indeed the \(j\)-th
  Witt addition polynomial is weighted homogeneous of weight \(p^j\)
  with coordinate \(i\) of weight \(p^i\), also for an arbitrary number
  of summands by composition. Apply this to the sum of the \(fm\)
  Frobenius translates of the baseline. The digits are polynomial
  functions of the Witt coordinates over \(\mathbf F_p\) by
  interpolation. A polynomial of weight less than \((p-1)fm\) sums to
  zero over \(k_m\) by the power sum formula, including its constant
  term.
\end{itemize}

\subsection{4. Removing a trace without dividing by the field
degree}\label{removing-a-trace-without-dividing-by-the-field-degree}

Write \(I_{j,m}=1_{A_m=0\bmod p^j}\) with \(I_{0,m}=1\), and \(b_{j,m}\)
for digit \(j\) of \(A_m\) starting at zero. Put
\(\delta_m(H)=[t^m](c_n(H)-c_n(0))\). For an expression \(G\) depending
on \(z\in k_m\) with a sum in \(k\), write \[
 S_m(G)=\operatorname{Tr}_{k/\mathbf F_p}\left(\sum_{z\in k_m}G(z)\right).
\] This convention applies below by \(q\)-Frobenius invariance of the
sum. A marked factor \(H(z)\) gives one absolute trace when summed over
an orbit, without a factor \(m/e\) for an orbit of length \(e\).

For odd \(p\) set \(s=p-1\). Then \[
\begin{aligned}
 \delta_m(H)={}&-\sum_{i=1}^s {s\choose i}
 S_m\big(H(\operatorname{Tr}_m H)^{i-1}
 I_{n-1,m} b_{n-1,m}^{s-i}\big)\\
 &+\mathbf 1_{p\mid m,\ n\ge2}\ s
 S_{m/p}\big(H I_{n-2,m/p} b_{n-2,m/p}^{s-1}\big).
\end{aligned}                                                     \tag{8}
\] A zeroth power means one. For \(p=2\) the formulas are \[
\begin{aligned}
 n=1:\quad &\delta_m(H)= S_m(H),\\
 n\ge2:\quad &\delta_m(H)= S_m(H I_{n-1,m})-
 \mathbf1_{2\mid m} S_{m/2}(H I_{n-2,m/2}).
\end{aligned}                                                     \tag{9}
\] Terms with false indicators are omitted.

\textbf{Proof.} Except at \((p,n)=(2,1)\), \[
 \frac{\Omega(u)^{p^{n-1}}-1}{p^n}\equiv
 \sum_{p\nmid l,\ l\ge1}u^l/l\pmod p .
\] Indeed the formal logarithm before division equals \(p^n\) times this
sum, and all exponential terms of order at least two vanish after the
division and reduction since \(n(j-1)-v_p(j!)\ge1\) for \(j\ge2\) in
these cases. At \((2,1)\) the quotient is exactly \(u/(1-u)\).

For \(m=el\) and \(p\nmid l\), (4) gives \(1/l\) times the change of the
splitting indicator at a degree-\(e\) point. This change is \[
 -I_{n-1,e}\big((b_{n-1,e}+\operatorname{Tr}_e H)^s-b_{n-1,e}^s\big).
\] On the indicated locus the last digit and absolute trace both scale
by \(l\) at level \(m\). Removing one trace as in (8) gives the factor
\(l^{s-1}=1/l\) in \(\mathbf F_p\). If \(p\mid l\), all terms with
\(i>1\) vanish. In the first term \(i=1\) the weight
\(I_{n-1,m} b_{n-1,m}^{s-1}\) is zero for \(n=1\) and otherwise equals
\(I_{n-2,m/p}b_{n-2,m/p}^{s-1}\) on \(k_{m/p}\). The extraneous orbits
are exactly those in this subfield, removed by the second line of (8).
At \(p=2\), \(n\ge2\) the corresponding weight is simply \(I_{n-1,m}\),
restricting to \(I_{n-2,m/2}\). For \(p=2,n=1\) every multiple is
wanted. This proves (8) and (9), even when \(p\) divides the orbit
length.

\subsection{5. Localizing the field
sums}\label{localizing-the-field-sums}

Fix a finite interval \([R,M]\) of prospective output degrees. The
threshold \(R\) below is uniform in \(M\). For \(R\le r\le M\) and each
prime \(\ell\mid r\) put \[
 a_\ell=\operatorname{lcm}\{m\le 2M:v_\ell(m)<v_\ell(r)\},
 \qquad W_r(X)=\prod_{\ell\mid r}(X^{q^{a_\ell}}-X).
\] Use lcm of the empty set equal to one. On \(k_m\) with \(m\le 2M\)
and \(r\nmid m\), the polynomial \(W_r\) vanishes identically. On
\(k_r\) it is nonzero at every element of exact degree \(r\), and zero
on all proper subfields. Its weight is at most \(\omega(r)\le\log_2 r\).

Set \(L=fr\). Allow \(H_r=W_r G\) for any \(G\in k[X]\) of weight at
most \[
 L+2(p-1)L^{2/3}.                                         \tag{10}
\] This is a linear space over \(\mathbf F_p\). Write
\(H=\sum_{r=R}^M H_r\). At a field sum over \(k_m\), \(m<R\), every
variation vanishes. For \(R\le m\le M\) only divisors \(r\) of \(m\)
occur. We must also exclude every degree beyond the requested
polynomial.

\textbf{Reason for the cutoff \(2M\).} For any \(m>M\), contributors
have \(r\le m/2\), either by divisibility for \(m\le2M\) or by size for
\(m>2M\). This same bound holds for \(m\) in the interval without a
fresh \(H_m\).

In either case with no fresh term, the weight of the restricted
variation is at most \(fm/2+O_{p,f}(m^{2/3}+\log m)\). Thus all main
sums in (8) and (9) vanish, by the power sum bound in §3 with \(R\)
sufficiently large. For the correction of (8) use this reasoning at its
own field degree \(m/p\). Even with a fresh variation at that degree,
its weight plus a constant is strictly smaller than \((p-1)fm/p\) for
\(m/p\ge R\), since \(p>2\). The correction in (8) is therefore
identically zero for these variations. At \(p=2\) apply the
no-fresh-term observation separately to the two sums of (9), indexed by
their own field degrees.

For \(p=2\) the construction can now be completed. On \(k_r\),
polynomial interpolation of degree \(<q^r\) allows \(G\) of weight
\(\le L\) to have arbitrary \(q\)-Frobenius compatible values. At one
orbit of degree \(r\) choose the values of \(H_r\) to have absolute
trace one, dividing by \(W_r\) there and setting \(G\) zero off the
orbit. If \(n=1\) this gives exactly \(t^r\). If \(n\ge2\), one orbit
splitting at \(n-1\) gives \(t^r+t^{2r}\), while an orbit splitting at
\(n-2\) but not \(n-1\) gives \(t^{2r}\). Both exist by §3. Adding the
two variations gives exactly \(t^r\). Equation (9) is linear, proving
(7) in characteristic two.

\subsection{6. Isolating a nonzero mixed difference at odd
primes}\label{isolating-a-nonzero-mixed-difference-at-odd-primes}

Assume \(s=p-1\ge2\). Choose \(H_r\) successively in increasing order.
At \(m=r\) the previous choices are fixed. The degree of the output as a
polynomial in the \(\mathbf F_p\)-parameters of \(H_r\) is at most
\(s\). Its \(s\)-fold additive difference on directions
\(Y_1,\ldots,Y_s\) is \[
 -s!\, S_r\left(I_{n-1,r}Y_1\prod_{j=2}^s\operatorname{Tr}_r Y_j\right).
 \tag{11}
\] Indeed all choices of the marked factor have equal sums, by grouping
into orbits. The \(Y_j\) vanish on proper subfields. Only exact-degree
orbits contribute, each with the product of the \(s\) absolute traces.
This also proves symmetry when \(p\mid r\).

We prove that (11) is nonzero on the spaces in (10). In fact we prove a
diagonal restriction of any fixed size \(K\), uniformly as \(r\) tends
to infinity. Reduce \[
 D(X)=I_{n-1,r}(X)W_r(X)^s
\] modulo \(X^{q^r}-X\) to degree at most \(q^r-1\). It is nonzero by
§3, its constant term is zero, and every exponent has weight
\(\le C+s\omega(r)\) with \(C\) independent of \(r,M\). Fix any nonzero
coefficient \(d_b=[X^b]D\), so \(0<b<p^L-1\) for large \(r\). Write
\(b_i\) for the digits of \(b\) in positions
\(i\in\mathbf Z/L\mathbf Z\).

For each \(h=1,\ldots,K\) independently color the \(L\) positions
uniformly and independently with colors \(1,\ldots,s\). Let \(u_{j,h}\)
have digit \(s-b_i\) at position \(i\) if it has color \(j\) in coloring
\(h\), and zero otherwise. We use directions \[
 Y_{j,h}=\alpha_j W_r X^{u_{j,h}},
 \qquad \alpha_j\in k^\times .
\] With probability tending to one each color count is within
\(L^{2/3}\) of \(L/s\) by the variance bound. Then (10) holds.

\textbf{Separation of rotations.} For every selection of
\(h_1,\ldots,h_s\) and cyclic shifts \(v_1=0,v_2,\ldots,v_s\), except
when all \(h_j\) coincide and all \(v_j=0\), we may simultaneously
require that the shifted digit supports miss at least \(c_s L\)
positions for some \(c_s>0\). To see this, group the colors by pairs
\((h_j,v_j)\). At a given position, each group tests one independent
color choice against a proper subset of the colors. The probability of
avoiding all tests is at least \(s^{-s}\). Greedily choose at least
\(L/(s^2+1)\) positions with disjoint underlying variables, since each
position shares variables with at most \(s^2\) others. The elementary
binomial lower-tail bound gives exponentially small failure probability
for this selection of \(h_j,v_j\). A union bound over \(K^s L^{s-1}\)
selections proves simultaneous separation. Positions with \(b_i=s\) only
help.

Expand the inner traces in (11), keeping the outer trace from \(k\) to
\(\mathbf F_p\) until the end. A term rotates each exponent
\(u_{j,h_j}\) by \(v_j\) as above. The remaining polynomial \[
 I_{n-1,r}\prod_{j=1}^s W_r^{p^{v_j}}
\] has weight at most \(C+s\omega(r)\) after reduction. For every
nonmatching selection, each monomial of the expanded product has at
least \(c_s L-O(\log L)\) empty positions before carrying and digit
total at most \(sL+O_{p}(L^{2/3}+\log L)\). Here we fold all raw digits
on the circle and add them without carries first. A positive multiple of
\(p^L-1\) must end with all digits \(s\) after cyclic carrying. Each
carry removes \(s\) tokens and fills at most one empty position. Only
\(O_p(L^{2/3}+\log L)\) carries could occur if the final weight were
\(sL\), a contradiction. The constant monomial would also sum to zero.
Thus every nonmatching selection has zero field sum.

For a matching selection, \(\sum_j u_{j,h}=p^L-1-b\) and only the
coefficient \(d_b\) of \(D\) contributes. The field sum before the outer
trace is \(-d_b\prod_j\alpha_j\). Choose \(\alpha_j\) to give nonzero
trace to \(\mathbf F_p\), possible by separability. Consequently the
tensor has entries zero off the diagonal and a fixed nonzero value on
the diagonal. This argument is uniform in the chosen coefficient and
masks.

\textbf{Surjectivity.} For clarity, nonvanishing by itself would not
suffice at general odd primes. On the finite span \(V\) of these
directions let \(F_r\) be the output coefficient with earlier choices
held fixed. For a nontrivial additive character \(\psi\) of
\(\mathbf F_p\), repeated Cauchy--Schwarz gives \[
 |\mathbf E_{x\in V}\psi(F_r(x))|^{2^s}
 \le \mathbf E_{y_1,\ldots,y_s\in V}\psi(\Delta_{y_1}\cdots\Delta_{y_s}F_r).
\] For a multilinear form the right side cannot decrease upon
restricting any one slot to a subspace. Averaging in that slot first
gives the indicator of a zero functional, which can only increase under
restriction. Restrict slot \(j\) to the span of its \(K\) directions.
These are independent by the diagonal tensor. Averaging the diagonal
form gives \((1-(1-1/p)^{s-1})^K\), by summing over the last slot.
Choose \(K\) so large that the \(2^s\)-th root is less than \(1/(p-1)\).
Fourier inversion then gives strictly positive probability for every
desired value in \(\mathbf F_p\).

This permits the choice at \(m=r\) for each successive \(r\) and never
alters smaller degrees. Section 5 excludes all output beyond \(M\). The
thresholds for the argument depend on the baseline and \(p,f\),
independently of \(M\). This proves Proposition 3.1.

\subsection{7. From a polynomial to all constant fields at
once}\label{from-a-polynomial-to-all-constant-fields-at-once}

The linear transformation on the right of (6) sends
\(t^R\mathbf F_p[t]\) onto the finitely supported functions on the
prime-to-\(p\) integers. Indeed, for prescribed \(y_D\) put \[
 a_e=\sum_{p\nmid j}\mu(j)\frac{y_{ej}}{ej}\quad (p\nmid e)
\] using the ordinary Möbius function. These coefficients have finite
support, and \(D\sum_{D\mid e,\ p\nmid e}a_e=y_D\). Choose \(b\) with
\(p^b\ge R\). The polynomial \(\sum_{p\nmid e} a_e t^{p^b e}\) has the
desired image, since \(D\mid p^b e\) if and only if \(D\mid e\). Apply
this to the desired difference from the baseline. This proves Theorem B,
including the claim about independent successive choices, by lifting the
Witt vector one coordinate at a time.

For Theorem A suppose that through stage \(n-1\) we have matched all
prime-to-\(p\) targets modulo \(p^n\). Prescribe \[
 y_D=p^{-n}\left(H_D/h_{n-1}(D)-1\right)\bmod p .
\] Decay for both sequences makes this finitely supported. Theorem B
gives a lift matching modulo \(p^{n+1}\). Start with (2) and iterate.
Compatible cyclic layers define the required geometric tower, and §2
forces the remaining indices. This proves A.

There is also an effective interpretation for a finite prescribed set of
prime-to-\(p\) degrees. After any fixed prefix, the next digits at just
those degrees can be found by exhaustive search over last-coordinate
polynomials. Proposition 3.1 proves termination, without a practical
degree bound. The finite zeta numerators may be recovered from point
counts and the genus. This is an existence proof with potentially very
large conductors.

\subsection{8. Holding the ramification
fixed}\label{holding-the-ramification-fixed}

We first show that after a lift has been chosen we can increase its last
break without changing \(c_n\). Take this lift as the new baseline. In
(8) and (9), any variation of polynomial weight at most two has all
field sums zero above a bound on the field degree depending only on this
baseline. This follows from §3, also for the correction terms treated at
their own field degree. Below that bound choose \(a\) divisible by all
those degrees. Then \[
 J_a(X)=X(X^{q^a}-X)
\] vanishes on all those fields. It has weight at most two, and its pole
order \(1+q^a\) is prime to \(p\). The same assertions about weights and
vanishing hold for sums of any two such polynomials. Thus \(J_a\) or
\(J_a+J_b\) with \(a>b\) leaves the whole polynomial \(c_n\) unchanged.

Adding a last-coordinate term is addition of the corresponding
order-\(p\) Artin--Schreier character embedded in the last subgroup. A
function of pole order \(d\) prime to \(p\) defines a local
Artin--Schreier character of upper break \(d\). For example, in the
degree-\(p\) extension a root has valuation \(-d\) and a base
uniformizer has valuation \(p\). A monomial in the two of valuation one
has root exponent prime to \(p\), so a nontrivial translation changes it
by an element of valuation \(1+d\). This gives the asserted break. If
this break exceeds the break of the old lift, the sum has exactly this
new break by testing on the upper ramification groups. Lower quotients
are unchanged.

For any finite collection of chosen lifts take the same sufficiently
large \(b\) and then \(a>b\), both divisible as above and with both pole
orders larger than all old breaks. The two choices have the same top
break, and give distinct extensions for each fixed old lift. Indeed two
surjective cyclic characters with the same field differ by a unit
multiplier modulo \(p^n\). Restricting to the top upper group forces the
multiplier to be one modulo \(p\). The order-\(p\) characters would then
cancel from the multiple of \(J_a\), leaving the character of \(J_b\)
equal to a multiple of the old lift, impossible by its larger break.

Now a compact family has only finitely many different residues of the
entire profile at each precision, by total boundedness. Starting at the
fixed prefix, at each vertex choose a lift for each next target residue
occurring there by §7. Only finitely many lifts occur at that stage.
Synchronize their top breaks by the preceding construction, retaining
both options at every vertex. For each target this gives a binary tree
of distinct fields with common breaks. Paths that diverge give different
infinite extensions since the subfield of each prescribed finite index
in a \(\mathbf Z_p\)-extension is unique. The genera agree by the
conductor-discriminant formula and Riemann--Hurwitz.

For the converse, with breaks fixed there are finitely many layer
choices at every level. For example a bound on the conductor puts the
abelian character on a fixed ray class group with finite degree-zero
part and cyclic degree image, hence there are only finitely many maps to
\(\mathbf Z/p^n\). The space of compatible towers with these breaks is
compact by the finite inverse limit description. The map to the supremum
metric is continuous by (6), uniformly in \(D\). This proves C. The
whole image in A is not relatively compact since its reduction modulo
\(p^2\) already contains infinitely many different functions.

\subsection{9. Finite specializations and
limitations}\label{finite-specializations-and-limitations}

The same lifting proposition gives a useful extra conclusion. If \(R_0\)
is a commutative finite free \(\mathbf Z_p\)-algebra generated by a
single unit \(u\), one may prescribe \((B_n(u)-1)/p^n\bmod p\)
arbitrarily in \(R_0/p\). Indeed the high powers of \(\bar u\) span that
algebra. This includes repeated roots. For a finite Frobenius-stable set
of prime-to-\(p\) roots of unity, take the monic product of their linear
factors over \(\mathbf Z_p\) as modulus. On that finite set \[
 Q_n(\xi^{p^{-n}})=Q_{n-1}(\xi^{p^{-(n-1)}})B_n(\xi^{p^{-n}}).
\] The inverse power denotes the unique inverse of powering by \(p^n\)
in the prime-to-\(p\) torsion. The limits can be prescribed
independently in \(1+p\mathcal O\) on orbit representatives, with Galois
conjugation elsewhere, by (7) and the finite étale Chinese remainder
theorem. The all-degree assertion in A concerns products over roots. It
does not assert unrestricted independent values at infinitely many
individual roots.

\subsection{10. A quantitative distribution
theorem}\label{a-quantitative-distribution-theorem}

The inverse method also gives a count in a growing family. The estimate
below uses a shorter degree mask.

\textbf{Theorem D.} Fix \(n\) and a polynomial prefix of length \(n-1\).
Choose the last Witt coordinate uniformly from monic degree-\(B\)
polynomials over \(k\), with \(p\nmid B\). For large \(B\) every choice
has upper break \(B\) at the last step (upper numbering over the
original base). Let \[
 R_B=\left\lfloor \tfrac13\sqrt{\log_q B}\right\rfloor,\qquad
 \mathcal D_B=\{D:1\le D\le R_B,\ p\nmid D\}.
\] The law of the vector (3) on \(\mathcal D_B\) has total variation
distance from uniform on \(\mathbf F_p^{\mathcal D_B}\) at most \[
 \exp(-\exp(c\sqrt{\log_q B}))
\] for a constant \(c>0\) and all sufficiently large \(B\). In
characteristic two the distance is exactly zero for sufficiently large
\(B\). The threshold is allowed to depend on the fixed prefix. The law
on the characters obtained from monic polynomials is uniform on their
image, since the last-coordinate map to characters is affine over
\(\mathbf F_p\).

\textbf{Proof.} The assertion about the last break follows by adding the
order-\(p\) character to the zero-coordinate lift as in §8. Write
\(R=R_B\). The parameter space for the monic polynomial is a translate
of the space of polynomials of degree \(<B\). Fix a nonzero linear
functional of the output with coefficients \(\lambda_D\). There is
\(D\in\mathcal D_B\) with \[
 \sum_{E\mid D}\lambda_E E\ne0
\] by triangularity. Choose \(r=Dp^a\) with \(R/p<r\le R\). By (6) the
functional has that same nonzero value on the monomial \(t^r\).

Define \[
 L_r(Z)=\operatorname{lcm}_{m\le2r,\ r\nmid m}(Z^m-1)
 \quad\text{in } k[Z],\qquad
 W(X)=L_r(\sigma)X,\quad \sigma X=X^q .
\] In the last expression \(\sigma\) acts by \(q\)-power, so a term
\(a_i Z^i\) gives \(a_i X^{q^i}\). Then \(W\) has weight at most one and
degree at most \(q^{2r^2+r}\). It vanishes on every field in the lcm.
Its rank on \(k_r\) over \(k\) is at least \(\varphi(r)\). Indeed the
normal basis theorem identifies this module for \(\sigma\) with
\(k[Z]/(Z^r-1)\). If \(r=p^v r'\) with \(p\nmid r'\), every root of
exact order \(r'\) has multiplicity \(p^v\) in \(Z^r-1\), and
multiplicity at most \(p^{v-1}\) in the lcm for \(v>0\), or zero for
\(v=0\). Subtracting the degree of the gcd proves the bound, including
\(r'=1\). Thus at most \(q^{r-\varphi(r)}=o(q^r)\) elements are excluded
by the kernel. In particular each required Frobenius class from §3 has
elements of exact degree \(r\) off that kernel. Directions \(W X^u\)
with \(0\le u<q^r\) have degree \(<B\) for large \(B\).

For odd \(p\) consider the top mixed difference of the digit vector,
which depends only on the prefix. For directions \(W X^u\) as in §6,
this difference of \(c_n\) is supported only at \(t^r\). Up to \(2r\) it
vanishes elsewhere by the mask. For \(m>2r\), the weight of the product
in (11), with \(r\) replaced by \(m\) in the field and the indicator, is
at most \((p-1)(fr+O_p((fr)^{2/3}))+O(1)<(p-1)fm\). The last-coordinate
degree \(B\) does not enter the indicator, which sees only the prefix.
In characteristic two use (9) and interpolate with \(W G\),
\(\deg G<q^r\), as in §5. Both orbit types needed there can be chosen
off the kernel, and \(t^r\) occurs as an exact change. The digit map is
affine in characteristic two, so this proves exact uniformity.

For odd \(p\) we strengthen the size \(K\) in §6. With \(L=fr\), draw
each coloring independently conditional on its color counts being as
equal as possible, fixing the same balanced counts for all colorings.
The probability of those counts before conditioning is at least
\((L+1)^{-s}\), since such a vector maximizes the multinomial
probability. Each bad event in the separation proof involves at most
\(s\) colorings. Its probability is at most \((L+1)^{s^2}\exp(-c_s' L)\)
after conditioning, with \(c_s'>0\). Thus one can take
\(K=\lfloor\exp(\epsilon_s L)\rfloor\) for small enough
\(\epsilon_s>0\), by the same union bound. The carry estimate holds with
room to spare. Since \(I_{n-1,r}W^s\) is nonzero on \(k_r\), the same
coefficient and trace argument yields a diagonal restriction of this
size. All directions belong to the full parameter space. The
mixed-difference estimate in §6 bounds every nontrivial Fourier
coefficient in absolute value by \(\exp(-c_p' K)\) with \(c_p'>0\).
Summation over fewer than \(p^R\) nontrivial characters bounds the total
variation distance by the asserted quantity, reducing \(c\) as
necessary.

\textbf{Consequence.} For a fixed finite set of prime-to-\(p\) degrees
and fixed precision \(p^{m+1}\), choose \(m\) successive monic Witt
coordinates independently at degrees \(B_1,\ldots,B_m\) prime to \(p\).
Start at level zero. In the iterated limit sending \(B_m\) to infinity
first, then \(B_{m-1}\) and so on, the class limits modulo \(p^{m+1}\)
are jointly uniform in the product of copies of
\((1+p\mathbf Z_p)/(1+p^{m+1}\mathbf Z_p)\). For an arbitrary
continuation the residue is already determined at level \(m\). Condition
on each fixed prefix and apply D to see that over each previous residue
vector all next lifts have the same limiting probability. At each
preceding finite degree there are only finitely many prefixes, so
iteration is legitimate. This does not give a simultaneous limit along
arbitrary choices of increasing degrees.

\subsection{11. A nonabelian extension of the digit
theorem}\label{a-nonabelian-extension-of-the-digit-theorem}

Here the comparison is between different lifts of the \textbf{same
quotient}. For general groups, the order of a nonsplit Frobenius need
not grow by \(p\) from one level to the next. Accordingly the formula
for \(B_n\) in §2 is not used between these levels.

\textbf{Theorem E.} Let \[
 1\longrightarrow Z\simeq\mathbf F_p\longrightarrow G
 \longrightarrow J\longrightarrow1
\] be a central extension of finite \(p\)-groups with \(|G|=p^n\). Fix a
connected \(J\)-cover of \(\mathbf A^1_k\), finite étale and totally
ramified at infinity in its compactification. The trivial cover is
allowed. Geometric \(G\)-lifts totally ramified at infinity exist. Fix
any one lift \(Y\). Write \(P_Y\) for the numerator of the
compactification, and \(h_Y(D)\) for its class number over \(k_D\).

\begin{itemize}
\tightlist
\item
  Every other lift \(Y'\) of this type with the quotient identified
  satisfies \(P_{Y'}/P_Y\in 1+p^n t\mathbf Z_p\langle t\rangle\). For
  some \(R\) every polynomial in \(t^R\mathbf F_p[t]\) occurs as
  \((P_{Y'}/P_Y-1)/p^n\bmod p\).
\item
  For \(p\nmid D\) the simultaneous values of \[
   \frac{h_{Y'}(D)/h_Y(D)-1}{p^n}\bmod p
  \] are exactly the finitely supported functions. Equivalently, the
  digits at place \(p^n\) of the integers \(h_{Y'}(D)\) themselves may
  be prescribed arbitrarily with finite support. All lower digits are
  fixed in this fiber.
\item
  For monic polynomial twists of large degree \(B\) prime to \(p\), the
  conclusion of Theorem D holds for these digits with the baseline lift
  fixed.
\end{itemize}

\textbf{Existence and central twisting.} On the affine base the
Artin--Schreier sequence and affine vanishing give
\(H^2_{\mathrm{et}}(\mathbf A^1_k,\mathbf F_p)=0\). For the constant
finite coefficient group, \(H^2\) of the étale fundamental group injects
into this group. Indeed in the low-degree sequence for the universal
pro-étale covering by connected finite étale covers, the direct limit of
\(H^1\) of those covers is zero, since each \(\mathbf F_p\)-torsor is
trivialized after another finite étale cover. Equivalently use the
five-term sequence at each finite Galois stage and pass to the filtered
limit. The pulled-back central extension class vanishes, giving a
continuous lift of the quotient representation, initially possibly not
surjective. Any two such lifts differ by a character into \(Z\) and
every such character is given by a polynomial \(H\) modulo \(g^p-g\), by
the same affine argument in degree one. Choosing a large pole order
prime to \(p\) beyond the ramification of the initial lift forces the
image of inertia to contain \(Z\) by the last upper group, and it
already surjects onto \(J\). This proves full inertia, connectedness and
geometricity.

For all these covers \(P_Y\equiv1\bmod p\). Indeed each local Euler
factor with Frobenius order \(p^j\) reduces to
\((1-t^{p^n\deg x})^{-1}\), whose product on the affine line is one
modulo \(p\). A central twist changes no local factor when the Frobenius
\(g\) has nonidentity image in \(J\), since \((gz)^p=g^p\) for
\(z\in Z\) and both \(g,gz\) are nontrivial of \(p\)-power order.
Otherwise the only possible change is the split-to-nonsplit comparison
in (4) or its inverse. This gives the ratio congruence. We use
identified homomorphisms throughout, harmless since local orders are
invariant under conjugation.

\textbf{Bounded weights for Frobenius class functions.} We supply
details because the usual Witt coordinates no longer suffice. Let
\(\mathcal R\) be the coordinate ring of the affine \(G\)-torsor \(Y\),
with a left action of \(G\) on functions. There is an element
\(e\in\mathcal R\) of trace one to \(k[X]\). Indeed the trace pairing
for a finite étale algebra is perfect and the trace is onto locally at
every maximal ideal by residue-field separability. Choose a faithful
upper unitriangular representation
\(\rho:G\hookrightarrow U_b(\mathbf F_p)\) by taking the regular
representation in a basis adapted to a trivial-factor flag. The flag
exists since every nonzero representation of a finite \(p\)-group in
characteristic \(p\) has a nonzero invariant vector, then one argues on
the quotient. Put \[
 V=\sum_{g\in G}g(e)\rho(g)^{-1}.
\] It is upper unitriangular, and \(g(V)=V\rho(g)\). Consequently
\(M=V^{[q]}V^{-1}\) has entries in \(k[X]\), where brackets indicate
entrywise powers. The product \[
 M^{[q^{m-1}]}\cdots M^{[q]} M=V^{[q^m]}V^{-1}=M_m
\] has entries of weight bounded independently of \(m\). Every monomial
in an entry traverses at most \(b-1\) strictly upper-triangular
positions, the remaining diagonal factors being one.

For \(x\in k_m\) and a geometric point \(y\) above \(x\), write
\(V(y)^{[q^m]}=V(y)\rho(g_y)\) by the action of Frobenius on the fiber.
The \(g_y\) are conjugate, with an inverse convention absorbed by the
choice of class function. Extend any \(\mathbf F_p\)-valued class
function \(a\) from \(\rho(G)\) to a polynomial \(A\) in matrix entries
over \(\mathbf F_p\) by finite interpolation. Its Frobenius value at
\(x\) is \[
 \sum_{y\mid x} e(y)\,A\big(V(y)^{-1}M_m(x)V(y)\big).
\] On expansion as a polynomial in the entries of \(M_m(x)\), the
coefficients are traces of fixed elements of \(\mathcal R\), hence fixed
polynomials in \(x\). The weights are therefore uniformly bounded. This
argument avoids assuming that a class function on \(G\) is invariant
under conjugation by the ambient unitriangular group.

\textbf{Applying the proof.} For odd \(p\) replace the weights
\(I_{n-1,m} b_{n-1,m}^{s-i}\) in (8) by the class functions \[
 a_i(g)=
 \begin{cases}
 z^{s-i}&g\in Z\text{ with additive coordinate }z,\\
 0&g\notin Z.
 \end{cases}
\] The correction in the second line becomes
\(s S_{m/p}(H a_1(g_{m/p}^p))\) for \(p\mid m\), evaluated pointwise,
where \(g_j\) denotes the Frobenius over \(k_j\). Indeed for
\(p\nmid l\) we have \(g^l\in Z\) exactly when \(g\in Z\) and its
coordinate scales by \(l\). For \(p\mid l\) the only extraneous term is
the marked linear one on \(k_{m/p}\). This proves the replacement
directly. For \(p=2,n\ge2\) the two indicators in (9) become
\(1_{g_m\in Z}\) and \(1_{g_{m/2}^2\in Z}\). For \(n=1\) the previous
proof applies.

All these weights have the required bound by the preceding argument. For
(11) the leading indicator is splitting in the \(J\)-cover. Exact-degree
points with prescribed conjugacy class in \(J\) are abundant by the same
twist count as in §3, counting the lifts with a given representative by
the order of its centralizer. At \(p=2\) and \(n\ge2\) use a split orbit
and an orbit whose \(J\)-Frobenius has order two. Such an element exists
in every nontrivial finite \(2\)-group. These give exactly the two tests
in §5. To retain full inertia under the variations, preserve Frobenius
at a finite set of places meeting every conjugacy class of the baseline
\(G\)-cover. The new image meets every conjugacy class and is therefore
all of \(G\) since every proper subgroup of a finite \(p\)-group lies in
a normal subgroup of index \(p\). If inertia were proper, a normal
subgroup of index \(p\) containing it would yield a connected unramified
degree-\(p\) cover of the projective line, necessarily constant. To
exclude this possibility preserve the Frobenius data at places of one
and the same large degree meeting every conjugacy class. Their images in
a constant quotient would have to be identical. Thus full inertia holds.
Alternatively one may add the large poles from §8 without changing the
digit polynomial, by the new weight bound.

Sections 5--7 now apply to the ratio in E, and §10 to its top
differences. The relative and absolute digit vectors differ by
translation modulo \(p\), since \(h_Y(D)\equiv1\bmod p\). The baseline
absolute digit has finite support by \(P_Y\equiv1\bmod p\) and decay at
fixed level. This proves E.

\textbf{Corollary.} Let \(G_\infty\) be any infinite countably based
pro-\(p\) group. Fix a descending cofinal chain of open normal subgroups
starting at \(G_\infty\), of successive index \(p\), and put \(G_n\)
equal to the quotient of order \(p^n\). At every \(n\ge1\) prescribe an
arbitrary finitely supported function on the positive prime-to-\(p\)
indices with values in \(\mathbf F_p\). There is a geometric
\(G_\infty\)-extension of \(k(X)\) totally ramified at infinity and
unramified elsewhere for which these functions are exactly \[
 D\longmapsto \left\lfloor h_n(D)/p^n\right\rfloor\bmod p .
\] One may start after any compatible fixed prefix. Indeed each
successive kernel is central because the action on its order-\(p\)
subgroup has \(p\)-power image in \(\mathbf F_p^\times\). Apply E
successively and take the compatible inverse limit of surjective
homomorphisms. Surjectivity follows from compactness and surjectivity on
every finite quotient. Such chains exist by refining a countable normal
basis using central order-\(p\) subgroups in finite \(p\)-groups. This
gives a single specified digit in each layer. It makes no assertion of
independent lower digits or of formula (1) for a noncyclic tower.

For historical context, the classical theory of embedding problems
already treats existence with \(p\)-group kernel. See D. Harbater,
\href{https://www2.math.upenn.edu/~harbater/v6Baall.pdf}{Embedding
Problems with Local Conditions} and the
\href{https://www2.math.upenn.edu/~harbater/isj00coradd.pdf}{correction
and addendum}. The point of E is the simultaneous prescription of
arithmetic digits.

\subsection{12. Sources and status}\label{sources-and-status}

\begin{itemize}
\tightlist
\item
  D. Wan, \href{https://arxiv.org/pdf/1912.01571\#page=9}{Zeta functions
  of \(\mathbf Z_p\)-towers of curves}, Theorem 5.1 and the paragraph
  following it. The question concerns information in higher digits for
  one-point towers. It is distinct from the question on rationality of
  infinite-order character functions in §6.
\item
  H. Kisilevsky,
  \href{https://msp.org/pjm/1997/181-3/pjm-v181-n3-p11-p.pdf}{A
  generalization of a result of Sinnott}, Proposition 1 and Corollary 2,
  and J. Ueki and H. Yoshizaki,
  \href{https://arxiv.org/pdf/2210.06182v9}{The \(p\)-adic limits of
  class numbers in \(\mathbf Z_p\)-towers}, Theorem 2.1, establish
  convergence results. No novelty is assigned to convergence or the
  basic successive congruence.
\item
  H. Yoshizaki, \href{https://arxiv.org/pdf/2211.15201\#page=8}{Weber's
  class number problem and its variants}, §§3.1 and 4.4, records the
  difficulty for geometric towers. This is historical motivation, not an
  assertion that subsequent work is absent.
\item
  Standard inputs are Artin--Schreier--Witt theory on an affine curve,
  finite-field trace and power sums, the Weil bound for curves and their
  twists, upper numbering for quotients, and finiteness of ray class
  groups in degree zero. The proof of the inverse statement uses no
  conjectural input or earlier private theorem.
\end{itemize}

The accompanying finite tests cover local formulas by truncated Euler
products, first-layer examples by finite-field counts, and diagonal
restrictions by exact cyclic convolution. These tests do not establish
either uniformity in the field degree or the infinite induction.

AI tools used: ChatGPT

\end{document}